\documentclass[11pt,twoside]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[letterpaper,textwidth=6.32in,textheight=8.86in,top=1.08in,headheight=20pt,headsep=15pt,footskip=27pt,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{ink}{HTML}{13384F}
\definecolor{teal}{HTML}{006858}
\definecolor{ruleblue}{HTML}{94B2B5}
\usepackage[colorlinks=true,linkcolor=ink,urlcolor=teal,citecolor=teal,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Gaussian Two-Means and the Cost of Product Rounds},pdfauthor={Joshua Nunley}}
\makeatletter
\newcommand{\roundhead}[1]{\vbox{\hbox to\textwidth{\sffamily\small\color{ink}#1}\vskip5pt{\color{ruleblue}\hrule height .45pt}}}
\def\ps@running{\let\@oddfoot\@empty\let\@evenfoot\@empty
\def\@oddhead{\roundhead{Gaussian Two-Means and the Cost of Product Rounds\hfil\color{teal}\bfseries\thepage}}
\def\@evenhead{\roundhead{\color{teal}\bfseries\thepage\hfil\color{ink}\mdseries Joshua Nunley}}}
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.3ex plus -.7ex minus -.2ex}{1.1ex}{\large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-1.95ex plus -.6ex minus -.2ex}{.75ex}{\normalsize\bfseries\color{ink}}}
\makeatother
\newtheoremstyle{result}{7pt plus 1pt}{6pt plus 1pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}

\newcommand{\BlackBox}{\ensuremath{\blacksquare}}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\N}{\mathcal N}

\newcommand{\Law}{\mathcal L}
\newcommand{\1}{\mathbf 1}
\newcommand{\cH}{\mathcal H}

\newcommand{\op}{\mathrm{op}}

\newcommand{\cov}{\operatorname{Cov}}
\newcommand{\dd}{\mathrm{d}}

\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries\color{ink}#1}\enspace}
\newcommand{\fin}{\hfill\BlackBox\par}
\allowdisplaybreaks[1]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\eps}{\varepsilon}

\newcommand{\mat}{\mathbf X}
\newcommand{\cL}{\mathcal L}
\newcommand{\cF}{\mathcal G}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Gaussian Two-Means and the Cost\\[4pt]of Product Rounds\par}
\vspace{10pt}
{\large Joshua Nunley\par}
\end{center}
\vspace{3pt}
\begingroup\small\noindent
{\sffamily\bfseries\color{teal}Abstract}\enspace
How well can two centers fit high-dimensional Gaussian noise? When dimension and sample size grow in any fixed positive ratio, a stable algorithm using a constant number of matrix products reaches the unrestricted training optimum to any fixed accuracy. Every near-optimal fit splits the sample asymptotically in half. The projections on its line have a common limiting distribution with an explicit interval missing from its support. We also determine the first-order loss under a limit of $m$ adaptive rounds of products of sublinear width. Taking the dimension limit first, the loss is asymptotic to an explicit positive constant divided by $m$. The proof shows that an optimal prediction price saturates all the constraints needed to realize the unrestricted optimum. Two distinct costs of delayed prediction contribute equally to the round loss.
\par\endgroup
\medskip
\section{Fitting noise}\label{sec:question}

Let $\mat$ have $n$ rows $X_i^\top$ of independent standard normal entries. Throughout,
$n,d\to\infty$ with $d/n\to u^2\in(0,\infty)$. Write $\bar X=n^{-1}\sum_i X_i$.
For a unit vector $q$ and two free centers $c_+,c_-\in\R^d$, consider
\[
 L(q)=\frac1n\|\mat q\|_1,\qquad
 G(c_+,c_-)=\frac1n\sum_i\left(\|X_i\|^2-\min_{s=\pm1}\|X_i-c_s\|^2\right).
\]
The first asks how far the sample can spread on one axis. The second measures training gain over the origin. The connection is delicate even for pure noise. For example, isolating a single point can save order one per observation. Passing from an arbitrary split to its signs drops both a centering and a normalization.

Call a direction stable if for an independent copy $\mat'$,
\[
 \lim_{\rho\uparrow1}\limsup_{n\to\infty}
 \E\left\|q(\mat)-q(\rho\mat+\sqrt{1-\rho^2}\mat')\right\|^2=0.
\]
Use the same independent seed on both samples if randomized. Stability of a fit refers to its oriented unit direction.

\begin{theorem}[Optimization]\label{th:fit}
For the constant $A=A(u)>u$ defined in~\eqref{eq:hopmin}, in probability,
\[
 \max_q L(q)=\max_{s\in\{-1,1\}^n}\frac{\|\mat^\top s\|}{n}\ \longrightarrow\ A,
 \qquad
 \max_{c_+,c_-}G(c_+,c_-)\ \longrightarrow\ u^2+A^2 .
\]
For any fixed accuracy a deterministic algorithm with stable direction attains both limits to that accuracy with probability tending to one, using a constant number of matrix-vector products and $O(nd)$ real operations. It can also return signs to the same accuracy.
\end{theorem}

All constants and choices of predictors may depend on $u$ and the accuracy. We make no assertion about the terminal score of Lloyd iteration or the cost of designing the predictor as the tolerance shrinks.

\begin{theorem}[Shape of every near optimum]\label{th:law}
Uniformly for directions within $o_p(1)$ of the maximum of $L$, the empirical law of $\mat q$ converges in probability in quadratic Wasserstein distance $W_2$ to the same symmetric law. It has density bounded by $1/\sqrt{2\pi}$ and support exactly
\[
                         (-\infty,-u^2/A]\cup[u^2/A,\infty).
\]
The law is given in~\eqref{eq:predictor}. The conclusion also holds on the line of any two centers within $o_p(1)$ of the maximum gain. With $q$ pointing from $c_-$ to $c_+$, their cluster proportions tend to $1/2$ and
\[
 c_\pm=\bar X\pm A q+o_p(1),\qquad \bar X^\top q=o_p(1).
\]
On an independent standard Gaussian observation, their conditional expected squared loss above the population optimum is
$u^2+(A-\sqrt{2/\pi})^2+o_p(1)$.
For global maximizers the smallest absolute projection in the binary problem and the smallest distance to the fitted bisector in two-means both converge in probability to $u^2/A$.
\end{theorem}

Here $W_2$ is the least root mean squared error under coupling. Uniformity allows any sample-dependent choice, including arbitrary tie assignments. Equivalently the conclusions hold simultaneously for all choices within each deterministic tolerance tending to zero. When centers coincide take any orientation.

\lead{Counting products.}
A round requests $\mat V$ and then $\mat^\top H$. Each request uses all previous replies and an independent seed, with unrestricted measurable processing. Either can be empty. Each width has a deterministic bound $o(d)$. First return $q$ after $m$ rounds, and evaluate either $L$ or the best gain with that direction for free. Write $A_m,G_m$ for the asymptotic optima. This means an upper bound up to $o_p(1)$ for every procedure and attainability to each fixed tolerance with probability tending to one. Section~\ref{sec:prices} specifies them by scalar prediction.

\begin{theorem}[Exact leading loss]\label{th:hopround}
With $R$ the unique minimizer in~\eqref{eq:hopmin} and $\gamma=-R'_+$, put
\[
 C_u=\frac{u^2}2\left(\int_0^1\frac{\sqrt{\gamma(t)}}{R(t)}\,\dd t\right)^2\in(0,\infty).
\]
Taking dimension to infinity first at each fixed $m\ge1$, then $m\to\infty$,
\[
     A-A_m\sim C_u/m,\qquad u^2+A^2-G_m\sim 2A C_u/m .
\]
One column per request suffices for attainment. If the procedure must also return the centers within the budget, the upper and achievable gains have the same first-order loss.
\end{theorem}

\subsection{Precedents and proof strategy}

The square of the binary optimum is the positive Gaussian Hopfield energy in our normalization. For pressure formulas see \citet{camillihopfield,alihop}. At $k=0$ in \citet[Theorem~1.3]{alihop}, the free energy divided by inverse temperature $\beta$ is within $\log(2)/\beta$ of half the expected normalized maximum squared. Thus the unrestricted value already follows by sending $\beta$ to infinity. See also \citet[Theorem~1.6 and Section~8]{fusohnscalar} for the scalar projection formula. Truncating the absolute value at $T$ costs at most $\|\mat\|_{\op}^2/(nT)$ on the sample. For computational studies see \citet{clup,numerical}.

For related normalized clustering \citet[Figure~5]{advani} predicted a gap by replicas. We allow the centers to move freely and obtain both the exact support and the whole law. The sample regime of \citet{rigidity} has $n/d\to\infty$ and studies, in particular, several simultaneous fits. Here the ratio remains finite and we study one fit.

The algorithmic template has close precedents in \citet[Corollary~3.1 and Theorems~3.4--3.5]{mz}, with regularity and optimizer conditions, and the general theory of \citet[Theorems~1.5 and 1.13]{hss}. Our inputs from projection pursuit \citep{full,restricted} are a family of necessary tests on unrestricted laws and a characterization for a fixed number of rounds. The main question is why the unrestricted optimizer can meet \emph{all} the constraints needed for stable attainment.

The answer comes from a variational problem. We show its minimizing reciprocal price touches the prediction constraint at every time. A moving threshold requires a curvature estimate, using the crossing calculations of \citet{lopattosk,chenzero} for the Sherrington--Kirkpatrick model. Two further issues arise for unrestricted fits. We compare unequal splits by coupling two diffusions and exclude loss of second moments on a small set of rows. Finally, on a finite grid the displacement uses an earlier price and the sign a later reciprocal price. Both errors matter in the equivalent of Theorem~\ref{th:hopround}.
\section{Two projection inputs}\label{sec:prices}

Write $B$ for standard Brownian motion and $\cF_t$ for its past enlarged at zero by an independent atomless seed and, when present, an independent real mark $\theta$ of finite second moment. Denote conditional expectation by $P_t$. For a positive continuous nondecreasing price $k$ and $U\in L^2(\cF_1)$ let
\[
 C_k(U)=k(0)\E U^2+\int_0^1 \E(U-P_tU)^2\,\dd k(t)
       =\int_{[0,1]}k\,\dd\Gamma_U,\qquad
 \Gamma_U(t)=\E(P_tU)^2,\quad\Gamma_U(0-)=0 .
\]
The second equality follows by integration by parts. The squared initial projection is charged at $k(0)$. The martingale has a continuous version after time zero.

\lead{Unrestricted directions.}
Use the necessity direction of \citet[Theorem~7, feasibility at a fixed mark law]{full}, with one column and schedule $t$. For iid marks observed alongside independent rows, almost surely every subsequential weak limit of the empirical laws of $(\theta_i,X_i^\top q)$ has, for each price specified below and each $\eps>0$, a representation
\begin{equation}\label{eq:marked}
   (\theta,Y),\quad Y=B_1+U,\qquad C_k(U)\le u^2\int_0^1 k(t)\dd t+\eps .
\end{equation}
The theorem uses $U=uD$. The required reciprocal $R=1/k$ is positive, nonincreasing, concave and piecewise linear. We can drop piecewise linearity by interpolation. Indeed $\E U^2\le C_k(U)/k(0)$, and the change of cost under a uniform perturbation of price is at most $\|\Delta k\|_\infty\E U^2$. Each test may use its own coupling. Take a constant mark for ordinary projections. The Gaussian operator norm bound $\|\mat\|_{\op}=O_p(\sqrt n)$ (also eventually almost surely by Gaussian tails) ensures tightness and uniform integrability of first moments. It leaves open escape of second moments.

\lead{The quadratic dual.}
For $c=R(1)>0$ and $\gamma=-R'_+$ let
\[
 T^R=cT+\int_0^1\gamma(t)P_tT\,\dd t .
\]
This weights the orthogonal increments of the martingale $P_tT$ by $R(t)$, including its initial value. Indeed integrate by parts against $R$. Equivalently approximate the integral of the projections by sums and use $P_sP_t=P_{\min(s,t)}$. Polarizing $C_k$ therefore gives
\begin{equation}\label{eq:square}
  2\E UT=C_k(U)+\int_{[0,1]}R\,\dd\Gamma_T-C_k(U-T^R),\qquad
  C_k(U-T^R)\ge k(0)\E(U-T^R)^2 .
\end{equation}
In applying this to a sign coupled with $Y$, we may add independent seed randomness to realize its conditional distribution. This preserves the cost of $U$.

\lead{Limited rounds.}
Use \citet[Theorem~2]{restricted} at rank one. Take $J=m+1$, $0=t_0\le\cdots\le t_J=1$, $\Delta_j=t_j-t_{j-1}$ and independent $g_j\sim\N(0,\Delta_j)$. Let $\cH_j$ contain exactly $g_1,\ldots,g_j$ and the initial independent seed. Write $\cL_{1,m}(u)$ for the $W_2$ closure of laws of $Y=\sum_j g_j+U$ over such deterministic grids and $U\in L^2(\cH_J)$ with
\begin{equation}\label{eq:remaining}
 \E U^2\le u^2(1-t_1),\qquad
 \E(U-\E[U\mid\cH_{j-1}])^2\le u^2(1-t_j),\qquad 1\le j\le J .
\end{equation}
The error before seeing $g_j$ uses the time left after that step. Every empirical law returned by an allowed procedure is within $o_p(1)$ in $W_2$ of this region. Conversely every member can be approached to each fixed tolerance with high probability by a deterministic stable direction in $m$ rounds of width one, in $O(nd)$ real operations.

Define
\begin{equation}\label{eq:values}
 A_m=\sup_{\Law(Y)\in\cL_{1,m}(u)}\E|Y|,\qquad
 H_m=\sup_{\Law(Y)\in\cL_{1,m}(u),\, S=\pm1,\,|\E S|<1}
 \frac{|\E Y(S-\E S)|}{\sqrt{1-(\E S)^2}} .
\end{equation}
Both objectives after optimizing signs are $1$-Lipschitz in $W_2$ by coupling, since the standardized sign has norm one. Thus the first gives the asserted operational optimum. We show $G_m=u^2+H_m^2$ in Section~\ref{sec:sample}.
\section{The optimal price}\label{sec:variation}

Minimize over continuous nonnegative concave nonincreasing $R$ on $[0,1]$, positive before one. Write $c=R(1)$ and $\gamma$ for the right-continuous version of $-R'$ on $[0,1)$. Thus $\gamma$ is nonnegative, nondecreasing and integrable. For a terminal sign $S$ in the Brownian experiment set
\[
 S_t=\E[S\mid\cF_t],\qquad
 \Gamma_S(t)=\E S_t^2,\qquad \Gamma_S(0-)=0.
\]
So $\dd\Gamma_S$ is a probability measure with possible atom at zero but none at one. Define
\begin{equation}\label{eq:hopmin}
 \mathcal F(R)=\frac{u^2}2\int_0^1\frac{\dd t}{R(t)}
     +\sup_{S=\pm1}\left\{\E S B_1+\frac12\int_{[0,1]} R\,\dd\Gamma_S\right\}.
\end{equation}
Here $A=\min_R\mathcal F(R)$ and we admit an infinite reciprocal integral. Since $\int R\,\dd\Gamma_S=c+\int\gamma\Gamma_S$, the sign term has a control representation. At every $R$ with $c>0$, \eqref{eq:marked} and \eqref{eq:square} with $T=\operatorname{sign}Y$ give $\E|Y|\le\mathcal F(R)$ on every unrestricted limiting law. Finite values can be approached after adding a small positive constant by monotone convergence.

There is a unique minimizer $R$. The constant sign and the inverse term bound $R(0)$ above and away from zero on bounded sublevels. Take a convergent subsequence on $[0,1)$ using concavity, monotonicity and $R(t)\ge(1-t)R(0)$. Set the value at one by continuity from the left. Fatou's lemma and passage for each fixed sign prove existence. Strict convexity of the reciprocal term proves uniqueness.

For the sign term use the zero-temperature Parisi equation and associated diffusion
\[
 v_t+\tfrac12(v_{xx}+\gamma v_x^2)=0,\quad v(1,x)=|x|,
\]
\[
 \dd X_t=\dd B_t+\gamma(t)v_x(t,X_t)\dd t,\quad X_0=0,
 \qquad b_t=v_x(t,X_t).
\]
We use the zero-temperature equation for general integrable nondecreasing coefficients as in \citet[Section~3]{chenzero}, in particular the control representation, the local derivative bounds, stability of the spatial derivatives under $L^1$ approximation of the coefficient, and the martingale identity for $b_t$. These facts are for any such coefficient, without an optimality requirement. Here $X$ extends continuously to time one by boundedness of $b$, and $X_1$ has density at most $1/\sqrt{2\pi}$ by a bridge comparison. Conditional on the Brownian bridge up to $t<1$, raising the endpoint by $h>0$ raises the solution there by at least $h$, since the drift is nondecreasing in position. The density at $t$ is therefore bounded by $1/\sqrt{2\pi t}$. Pass to the weak limit. Since $v(t,\cdot)$ converges uniformly to the absolute value, convexity gives $b_1=\operatorname{sign}(X_1)$ by continuous extension almost surely. More explicitly, for a progressive control $|w|\le1$, It\^o's formula gives
\begin{align*}
 v(0,0)&=\E|Z_1|-\tfrac12\E\int_0^1\gamma w^2
           +\tfrac12\E\int_0^1\gamma(w-v_x(t,Z_t))^2,\qquad
 Z_t=B_t+\int_0^t\gamma w .
\end{align*}
Taking the supremum of the first two terms, write the absolute value as a maximum over terminal signs and optimize the control at fixed sign by $w_t=S_t$. The simultaneous optimizers are $w=b$ and $S=b_1$. This sign attains the supremum in~\eqref{eq:hopmin}. Indeed the completion of the square in the control formula applies up to any earlier time, with the omitted drift and running cost bounded by a constant times $\int_t^1\gamma$ and omitted Brownian increment of mean absolute value $O(\sqrt{1-t})$.

Write $\Gamma(t)=\E b_t^2$ and $M(t)=\Gamma'(t)=\E v_{xx}(t,X_t)^2>0$ before one, by \citet[Lemma~3.8]{chenzero} and strict positivity of the second derivative. In particular $\Gamma(0)=0$, $\Gamma(1)=1$. First $\int_0^1 R^{-2}<\infty$ by varying $R$ upwards by a constant. The derivative of the supremum in~\eqref{eq:hopmin} in that direction is $1/2$. For any competing $R_0$ the derivative of that supremum along the segment from $R$ to $R_0$ is
\[
                    \tfrac12\int (R_0-R)\,\dd\Gamma .
\]
To see this, sandwich the difference quotient by the two optimizing signs. Their $\Gamma$ functions converge pointwise before one to the one at $R$ as the segment parameter tends to zero. Indeed the drifts converge in integrated locally uniform norm on compact time prefixes by the derivative bounds, hence the diffusions driven by a common Brownian motion converge there by Gronwall. Local uniform convergence in space suffices by localization using the integrated bound on both drifts. Integrate against the two integrable coefficients and include the terminal constants. The inverse term can be differentiated by domination.

Set
\[
  h(t)=\Gamma(t)-u^2\int_0^t R(s)^{-2}\dd s,\qquad
  H(t)=\int_t^1 h(s)\dd s .
\]
The first variation gives $h(1)\ge0$ with equality if $c>0$, and
\begin{equation}\label{eq:hopcontact}
          H\ge0,\qquad H=0\quad\text{on the support of }\dd\gamma .
\end{equation}
Here $\gamma(0-)=0$. Indeed increasing the coefficient from $t$ onward gives the test $H(t)$ up to the factor $1/2$. For the reverse direction subtract a small fraction of the measure $\dd\gamma$ on any compact interval, retaining its complement. At each point of support before one we have $h(t)=0$ and $h'(t)\le0$. At zero use $h(0)=0$ and one-sided derivatives.

We will prove
\begin{equation}\label{eq:hopidentity}
                    M(t)R(t)^2=u^2\quad(0\le t<1).
\end{equation}
\section{Curvature on an interval of constant slope}\label{sec:hopcross}

Here is the curvature statement used in the proof. It holds for \emph{any} integrable nonnegative nondecreasing $\gamma$ in the zero-temperature equation with terminal absolute value and starting point zero. Write $M$ as above. On every open interval where $\gamma$ is a constant $m>0$,
\begin{equation}\label{eq:movingcross}
      M'\ge0\quad\Longrightarrow\quad
         M M''>\tfrac32(M')^2 .
\end{equation}
Thus $M^{-1/2}$ has strictly negative second derivative wherever it is nonincreasing. This is stronger than the implication at $M'=0$ in \citet[Proposition~4.2]{chenzero}. We need the factor $3/2$ even to compare with a linear price reciprocal. The arbitrary-level argument has a close positive-temperature precedent. In the notation of \citet[Section~5, (5.5) and (5.8)]{lopattosk}, integration gives $f=-\E_\rho\Psi\le\E_\rho Q$ and the covariance calculation gives $f_t>(\E_\rho Q)f$. Thus the analogous implication for $f\ge0$ is already implicit there. We establish strictness directly at zero temperature using the estimates of \citet{chenzero}, since a limit of strict inequalities would lose it.

\lead{Identities used from the crossing argument.}
For this calculation only, adopt the variables in \citet[Sections~3 and 4.1]{chenzero}, which build on \citet{lopattosk}. We spell out the inputs to avoid ambiguity between derivatives at fixed position and at fixed slope. At each time change variables on the positive half-line to $B=v_x(t,x)$, between zero and one. Set
\[
 c=v_{xx}(t,x),\quad z=-c_B/2,\quad \kappa=z-mB,\quad J=z_B-m,
 \quad w=2\rho_t(x)c,\qquad \Phi=2z^2-mc,
\]
where $\rho_t$ is the density of $X_t$ and $c$ here is a function, unrelated to the terminal constant. Use
\[
 Q(t,x)=\rho_t(x)e^{-mv(t,x)},\quad r=-(\log Q)_x,\quad
 H_*=Q_{xx}/Q,\quad N=r+\kappa .
\]
An $x$-independent normalization of $Q$ does not affect the formulas. The following identities and inequalities use only the prescribed coefficient. In particular there is no assumption on the support of an SK minimizer. Although (3.1) there sets a default of the minimizing coefficient, the proofs of the cited facts in Section~3 and of the identities on a constant interval in Section~4.1 apply to every coefficient in their class (1.4).
\begin{align*}
 &\int_0^1w\dd B=M,\qquad \int_0^1 w\Phi\dd B=M'/2,\qquad
      (\log w)_B=-(N+z)/c,\\
 &\Phi_t=cJ\Phi+G,\qquad G=2cz(3zJ-cJ_B),\\
 &(\log w)_t=H_*/2+R_1+R_0-cJ,\qquad
   R_1=\kappa r+\kappa^2/2,\quad R_0=2cJ-mc/2-z^2/2,\\
 &\kappa,J,J_B,r,r_x\ge0,\qquad cJ_B\le3zJ .
\end{align*}
Here $t$ derivatives hold $B$ fixed. Moreover $H_*,\Phi$ are strictly increasing in $B$ and $R_1$ is nondecreasing. See Propositions 3.7 and 3.11, Lemmas 3.8 and 3.12 and equations (4.6)--(4.15) there. In particular the identities before (4.12) and the derivative $(R_1)_B=JN+\kappa r_x/c$ hold without the zero-level condition used later there. Proposition 3.7 passes the density properties to general coefficients and Proposition 3.11 uses step approximations agreeing on a compact subinterval. The integrations and differentiations below use the bounds in Lemma 3.13 and Appendix B there. In particular under $w\,\dd B$ the displayed time derivatives and their products used below are integrable locally uniformly in time. The bounds at $B=1$ also give $wcz\to0$ and $wczR_0\to0$.

\lead{Centering at a nonzero level.}
In this section only $k$ denotes a logarithmic derivative, distinct from the price $1/R$. Use expectation and covariance with density $w/M$ on $(0,1)$ and put
\[
                 k=\E\Phi=\frac{M'}{2M}.
\]
At the time under consideration assume $k\ge0$. Differentiation and cancellation of the $cJ$ terms give
\begin{equation}\label{eq:hopcov}
  k'=\cov(\Phi,H_*/2+R_1)+\cov(\Phi,R_0)+\E G+k\E(cJ).
\end{equation}
The first covariance is strictly positive by multiplying differences on two independent draws. We show that the middle two terms together are nonnegative and that $\E(cJ)\ge k$. The last term is important since we need $k'>k^2$.

Define
\[
 F(B)=\int_B^1 w(\Phi-k)\dd B,\quad \tau=F/w,\qquad
 L=cJ-z(N+z).
\]
Monotonicity of $\Phi$ and centering give $F\ge0$. Since $(cz)_B=cJ-\Phi$,
\[
       (wcz)_B=w(L-\Phi),\qquad
       (wcz-F)_B=w(L-k).
\]
In particular $\E L=k$, proving $\E(cJ)\ge k$. Also $L$ is strictly decreasing. Indeed $(cJ)_B\le zJ$ while $z_B=m+J$ and $N_B=r_x/c+J$ give $[z(N+z)]_B>zJ$ on the interior. Both endpoint values of $wcz-F$ vanish. It follows that
\[
                            0\le\tau\le cz .
\]
Finally integrate by parts with $F$ and use $(R_0)_B=2cJ_B-5zJ$. The endpoint terms vanish by the bound just obtained, and the absolute integral with $\tau|(R_0)_B|$ is finite by $cJ_B\le3zJ$ and the same bounds as in \citet[(4.21)--(4.22)]{chenzero}. This gives
\begin{align*}
 \cov(\Phi,R_0)+\E G
 &=\E[2cJ_B(\tau-cz)+zJ(6cz-5\tau)]\\
 &\ge\E[zJ\tau]\ge0 .
\end{align*}
Thus~\eqref{eq:hopcov} proves $k'>k^2$, exactly~\eqref{eq:movingcross}.
\section{Every time is a contact}

Return to the minimizer and restore $k=1/R$. There is no interval up to one on which $\gamma$ is constant. Otherwise $R$ is linear there and $c=R(1)>0$ by integrability of $R^{-2}$. Thus $h(1)=0$. But $M(t)\to\infty$ at one in this case, which gives $h'(t)>0$ near one, contradicting $H\ge0$.

To see the divergence let the final constant be $m\ge0$. On the last interval the transition density from any fixed earlier time $s$ of that interval to $t>s$ is the ordinary Gaussian heat kernel times $\exp(m(v(t,y)-v(s,x)))$ at the two endpoints. This follows by the exponential change of measure since $\exp(mv)$ solves the backward heat equation there. Restricting $X_s$ to a bounded interval of positive probability gives a uniform positive lower bound on the density of $X_t$ near zero as $t\uparrow1$. Further, $v_x(t,\sqrt{1-t})$ tends to $\E\operatorname{sign}(1+Z)>0$ for standard normal $Z$, directly by the last heat step. Evenness and Cauchy--Schwarz on $[-\sqrt{1-t},\sqrt{1-t}]$ yield $M(t)\gtrsim(1-t)^{-1/2}$.

Suppose there is a component $(a,b)$ of the complement of the support of $\dd\gamma$ with both endpoints in the support, including the possibility $a=0$ in the support. Then $b<1$, and $\gamma=m>0$ on it. There $R$ is linear with slope $-m$. At both endpoints $M R^2\le u^2$ by~\eqref{eq:hopcontact}. In the interior $M R^2$ can have no local maximum. Indeed at a critical point $(\log M)'=2m/R>0$, and~\eqref{eq:movingcross} gives $(\log(M R^2))''>0$. Thus $M R^2<u^2$ in the interior, contradicting $h(a)=h(b)=0$. Finally if the support starts at $b>0$, then on $(0,b)$ we have $\gamma=0$, $R$ constant and $M'=\E v_{xxx}(t,X_t)^2>0$ by the heat equation. The strict inequality follows from full support of $X_t$ and the distinct finite limits of $v_x$ at the two ends of the line. This again contradicts $h(0)=h(b)=0$ since $M(b)R(b)^2\le u^2$.

Hence $h=0$ everywhere and $M R^2=u^2$ before one. This proves~\eqref{eq:hopidentity}. The case of a linear segment up to one in the preceding argument is distinct from a positive value $R(1)$ with slopes that become unbounded.

\subsection{An optimal predictor and a single law}

Put $S=b_1$ and define
\begin{equation}\label{eq:predictor}
 U_*=\int_0^1 R(t)\dd b_t=c S+\int_0^1\gamma(t)b_t\dd t,\qquad
 Y_*=B_1+U_*=X_1+c\,\operatorname{sign}(X_1).
\end{equation}
Here $c=R(1)$ and $X_t$ starts at zero. The first equality is integration by parts, using $b_0=0$. By the martingale isometry and~\eqref{eq:hopidentity},
\[
 \E\big[(U_*-\E[U_*\mid\cF_t])^2\big]
                     =\int_t^1 R^2 M=u^2(1-t).
\]
Every residual budget in continuous time is tight. On the other hand
\[
 \E|Y_*|=\E S B_1+\int R\,\dd\Gamma
            =\mathcal F(R)=A
\]
since $\int R\,\dd\Gamma=u^2\int 1/R$. This gives the target for approximation by delayed predictors in Section~\ref{sec:hopround}.

\lead{The width of the empty interval.}
In fact the limiting distribution misses exactly the interval between $-u^2/A$ and $u^2/A$ in its support. Indeed let $j(t)=\E v_{xx}(t,X_t)$. The differentiated equation, or the second martingale identity used in \citet[Lemma~3.8]{chenzero}, gives
\[
 j(t)=j(0)-\int_0^t\gamma M
       =j(0)-u^2\big(1/R(t)-1/R(0)\big).
\]
Positivity implies $c>0$. Thus $M$ is bounded. As $t\uparrow1$, $j(t)\to0$. Outside $[-\epsilon,\epsilon]$ the integral in space of $v_{xx}$ tends to zero by convexity and convergence to the absolute value. Apply the uniform density bound near time one. Inside this interval Cauchy--Schwarz and bounded $M$ give a bound $O(\sqrt\epsilon)$. Consequently $j(t)=u^2(1/c-1/R(t))$. Since $\dd b_t=v_{xx}(t,X_t)\dd B_t$,
\[
             A=\int_0^1 j(t)\dd t+u^2\int_0^1 1/R(t)\dd t=u^2/c .
\]
Every open interval has positive probability under $X_1$. End a short time before one inside a smaller interval, an event of positive probability by bounded drift on that prefix. The integrated remaining drift is arbitrarily small and the Brownian increment has a positive probability of staying small. This proves the support statement for $Y_*$. It also yields
\[
                   R(0)=u(1+u)/A
\]
since $j(0)=\sqrt{M(0)}=u/R(0)$.

\lead{Uniqueness even without a computational restriction.}
Consider $Y=B_1+U$ and any terminal binary $S$ with $C_k(U)\le u^2\int k+\eps$. Writing $S_t=P_tS$, \eqref{eq:square} gives
\[
 A+\eps/2-\E SY\ \ge\
 \frac{\E\!\left[\left(U-cS-\int_0^1\gamma S_t\dd t\right)^2\right]}{2R(0)}
       + v(0,0)-\E S B_1-\tfrac12\int_0^1\gamma(t)\E S_t^2\dd t .
\]
The numerator denotes the expectation of the squared error. The last three terms together are nonnegative. More precisely, for $Z_t=B_t+\int_0^t\gamma S_s\dd s$ they equal
\[
      \E[|Z_1|-S Z_1]
          +\tfrac12\int_0^1\gamma(t)\E(S_t-v_x(t,Z_t))^2\dd t
\]
by the verification formula. Consequently when $\eps\to0$ and $\E SY\to A$, $Z_1-X_1$ tends to zero in $L^2$ on each respective input space. Use the same Brownian motion, Cauchy--Schwarz and Gronwall on compact prefixes, then bound each remaining drift integral by $\int_t^1\gamma$. Since $X_1$ has no atom at zero, the signs converge in probability to $\operatorname{sign}(X_1)$. The square term therefore gives $W_2$ convergence to the law of $Y_*$. The shift by $c$ away from zero preserves symmetry and the upper density bound.

In particular every unrestricted weak limiting law with absolute score $A$ equals $\Law(Y_*)$, using~\eqref{eq:marked} with errors tending to zero. We still need a sample argument to get $W_2$ convergence.
\section{Paying for imbalance}\label{sec:balance}

Within this section $m\in[0,1)$ denotes the mean of a binary sign, and $a=\sqrt{1-m^2}$. By joint reflection of $S$ and $B$ we can treat negative means as well. For a nonnegative nondecreasing step function $\lambda$, define
\begin{equation}\label{eq:signprice}
 V_\lambda(m)=\sup_{S=\pm1,\ \E S=m}
    \left\{\frac{\E S B_1}{a}
         +\frac1{2a^2}\int_0^1\lambda(t)\big(\E S_t^2-m^2\big)\dd t\right\}.
\end{equation}
At a piecewise linear reciprocal $R_0(t)=c+\int_t^1\lambda$, this is the sign term of~\eqref{eq:hopmin} less $c/2$, with $S$ replaced by $T=(S-m)/a$ in the objective and with the stated constraint. We need a bound uniform over interpolants of the optimal $R$.

\subsection{A strict inequality by changing the starting point}

For fixed $\lambda,m$ set $\gamma=\lambda/a$. Let $v(t,x)$ solve
\[
       v_t+\tfrac12(v_{xx}+\gamma(t)v_x^2)=0,\qquad v(1,x)=|x|.
\]
On an interval of constant $\gamma>0$ apply the heat semigroup to the exponential of $\gamma$ times the next value and take the logarithm divided by $\gamma$. At zero use the heat semigroup directly. This gives an even convex function with derivative bounded by one, strictly increasing from $-1$ to $1$ as a function of $x$ before the terminal time. Strict increase of the derivative follows on the last interval by smoothing the corner, and propagates backwards by the log integral formula. On any compact time prefix the spatial Lipschitz bounds on the derivative are finite.

Choose $x$ so $v_x(0,x)=m$ and let
\[
       X_0=x,\qquad \dd X_t=\dd B_t+\gamma(t)v_x(t,X_t)\dd t .
\]
There is a unique solution before one, extending continuously to one by the drift bound. It has no terminal atom by bounded drift and change of measure. Differentiating the equation shows $v_x(t,X_t)$ is a bounded martingale, with terminal value $S=\operatorname{sign}X_1$, so it is exactly $S_t$. In particular $\E S=m$.

This sign attains~\eqref{eq:signprice}, and
\[
      V_\lambda(m)=\frac{v(0,x)-mx}{a}
                        -\frac{m^2}{2a^2}\int_0^1\lambda .
\]
Indeed It\^{o}'s formula and completing a square give
\[
 v(0,x)=\sup_{|w|\le1}
 \left\{\E\left|x+B_1+\int\gamma w\right|
                       -\tfrac12\E\int\gamma w^2\right\}
\]
over progressive controls, attained by the displayed drift control. Write the absolute value as the maximum over signs and first optimize $w$ given the terminal sign, obtaining its conditional mean. Thus $v(0,x)$ is the supremum of $x\E S+\E S B_1+\tfrac12\int\gamma\E S_t^2$ over all signs. The optimizing sign has the prescribed mean by the choice of $x$.

For $0<m<1$ differentiation gives
\begin{equation}\label{eq:balancediff}
   a^3 V_\lambda'(m)
      =-a^2x+m\left(\E S B_1+\int\gamma(\E S_t^2-1)\right)
      =-\{\E X_1-m\E|X_1|\}.
\end{equation}
To justify differentiation, the heat recursion is differentiable in the positive scaling of $\lambda$ by Gaussian integration with exponential linear growth. Its second spatial derivative at time zero is positive by the same smoothing argument. In the derivative of $v(0,x)-mx$ the terms involving the change of $x$ cancel. The derivative in the scale can be evaluated at the maximizing sign above since the sign gives an affine lower support. Finally $\E X_1=x+m\int\gamma$ and $\E|X_1|=mx+\E S B_1+\int\gamma\E S_t^2$.

Start an independent copy $X'$ at $-x$ with the same drift. Its law is that of $-X$. The braced quantity in~\eqref{eq:balancediff} is
\begin{equation}\label{eq:nocross}
   2\E[(X_1-X'_1)\1_{\{X_1>0,\,X'_1>0\}}]
   =2\E[(X_1-X'_1)\1_{\{X_1>0,\,X'_1>0,\,X_t>X'_t\ (0\le t\le1)\}}].
\end{equation}
After a first meeting the two continuations are exchangeable. The last integrand is nonnegative. We give uniform strict bounds, since strictness for each individual price would not suffice.

\lead{A quadratic loss for full search.}
Here $\gamma$ is nondecreasing. For $m\le1/2$ and $\int\gamma\le M$, we claim that the last expectation in~\eqref{eq:nocross} is at least a fixed positive multiple of $m$. Up to time $1/2$ the drift is bounded by $2M$. Thus
\[
       m\le\PP\left(\min_{0\le t\le1/2}(x+B_t+2Mt)>0\right)\le C_M x
\]
by the reflection formula with constant drift. Here the sign expectation is the probability of staying positive through time one, by symmetry after the first hit of zero. Also $x$ is uniformly bounded since $|X_1-x-B_1|\le M$ and the negative terminal probability is at least $1/4$. Meanwhile the Brownian difference starting at $2x$, of variance rate two, has probability at least $c_M x$ of staying positive through time $1/2$ and ending in $[1,2]$. Indeed its killed density at that time is the difference of the standard normal densities centered at $2x$ and $-2x$, and $x$ is bounded. Independently require the sum of the Brownian motions at time $1/2$ to lie in $[-1,1]$. By monotonicity the actual difference dominates the Brownian difference throughout this event. Thus the positions at time $1/2$ are bounded and separated by at least one. Require each fresh Brownian path to stay in a small uniform tube about a fixed linear path, the lower one ending above the position bound plus $M+2$ and the upper one two higher still. The drift difference is nonnegative while ordered. These events have uniformly positive probability and give positive endpoints separated by at least one.

Hence when $\int\lambda\le R(0)$ we can use $M=2R(0)$ up to $m=1/2$. Integrate~\eqref{eq:balancediff} to $\min(m,1/2)$ and use monotonicity thereafter. At $m=0$ the optimizer is the unconstrained sign, by symmetry. Passing through piecewise linear interpolants of $R$ gives a constant $\eta_u>0$ such that
\begin{equation}\label{eq:imbalance}
 \frac{u^2}2\int_0^1 k+\E TB_1+\frac12\int_{[0,1]}R\,\dd\Gamma_T
                      \le A-\eta_u m^2 .
\end{equation}
The error in the sign integral is bounded by the uniform interpolation error, independently of $m$, since $\dd\Gamma_T$ is a probability measure. Applying~\eqref{eq:marked} and~\eqref{eq:square} and letting the tolerance vanish gives the same upper bound on $\E YT$ for each unrestricted limiting law. Replacing $S$ by $-S$ also controls the absolute value.
\section{From limiting laws to free centers}\label{sec:sample}

By tightness,~\eqref{eq:marked} and the absolute score bound, $\max_q L(q)\le A+o_p(1)$. Also $A>u$. Indeed take $q=\bar X/\|\bar X\|$. The centered rows are independent of $\bar X$, so their projections have the law of iid standard normals with their empirical mean subtracted. Thus $L(q)\to\E|Z+u|>u$ in probability for $Z\sim\N(0,1)$.

\subsection{Can second moments escape?}

We show that any $q$ with $L(q)=A+o_p(1)$ has empirical law converging to $\Law(Y_*)$ in $W_2$. Weak convergence already follows from uniqueness and first-moment control. The issue is a possible concentration of squared projection on a vanishing fraction of the sample.

Fix $\ell=o(n)$, increasing it to at least one. Uniformly over sets $I$ of at most $\ell$ rows,
\begin{equation}\label{eq:sparse}
            \|\mat_I\|_{\op}/\sqrt n\le u+o_p(1).
\end{equation}
Indeed take fixed-mesh nets of the unit spheres on the row-index side of size $\exp(O(\ell))$ per set. For each net point the image under $\mat_I^\top$ is standard Gaussian. A union bound over $\exp(o(n))$ tests followed by taking the mesh arbitrarily small gives~\eqref{eq:sparse}.

Fix $|I|=\ell$ and condition on these rows. Denote their span by $V_I$. Write
$q=r w+\sqrt{1-r^2}\,q'$ with unit $w\in V_I$, $q'\perp V_I$ unit, $0\le r\le1$. For fixed $w,r$ the retained projections have form
\[
                   r Z_i+\sqrt{1-r^2}\,W_i^\top q',
\]
where $Z_i$ are independent standard normal marks independent of the $(n-\ell)$ by $(d-\ell)$ standard Gaussian matrix with rows $W_i^\top$, using coordinates on $V_I^\perp$.

\begin{lemma}\label{lem:deletion}
For this fixed pair the maximum over $q'$ of the mean retained absolute projection is at most
\[
                    A-\frac{u^2}2\int_0^{r^2} k(t)\dd t+o_p(1).
\]
\end{lemma}
\begin{proof}
Put $\tau=r^2$. For $0<\tau<1$ test a weak limit of the marked projections $(Z_i,W_i^\top q')$ at price $\tilde k(s)=k(\tau+(1-\tau)s)$. Its reciprocal is again admissible. By~\eqref{eq:marked} represent the second component as $\widetilde B_1+U$. Embed the mark as $B_\tau/\sqrt\tau$ and the independent Brownian motion as the rescaled increments of $B$ after $\tau$. Use an independent initial seed. The combined variable is now $B_1+U'$ with $U'=\sqrt{1-\tau}\,U$. The unused prefix bridge is independent of the entire experiment. For $t\ge\tau$ the residual squared norms are the corresponding suffix residuals times $1-\tau$. Before $\tau$ they are at most $\E(U')^2$. Thus
\[
 C_k(U')\le(1-\tau)C_{\tilde k}(U)
             \le u^2\int_\tau^1 k(t)\dd t+(1-\tau)\eps .
\]
Apply~\eqref{eq:square} with the sign of the combined variable and use~\eqref{eq:hopmin}. First moments pass to the limit. At zero use the original bound, and at one take $U'=0$.
\end{proof}

For each fixed $\epsilon>0$, the loss in the lemma is bounded below by a positive constant for $r\ge\epsilon$. The retained maximum is $1/\sqrt{n-\ell}$-Lipschitz in all the retained Gaussian entries in Frobenius norm. Its distribution conditional on the deleted rows depends only on $r$ and the dimensions. Concentration around a median thus makes a violation by any fixed tolerance exponentially unlikely in $n$. Take fixed fine nets of the angle $\arccos r$ for $r\ge\epsilon$ and of the unit sphere of $V_I$ given the deleted rows. There are $\exp(o(n))$ tests including the sets. On the event of a bounded normalized operator norm the interpolation error is bounded by a constant times the mesh. Deleted rows themselves contribute at most $\sqrt{\ell/n}\|\mat\|_{\op}/\sqrt n$. Consequently near equality forces $\max_I\|\operatorname{proj}_{V_I} q\|=o_p(1)$. By~\eqref{eq:sparse},
\[
                  \max_{|I|\le\ell} n^{-1}\|\mat_I q\|^2=o_p(1).
\]
This holds for every deterministic $\ell=o(n)$. If uniform integrability in probability failed, some thresholds tending to infinity along a subsequence would capture fixed positive second moment with probability bounded away from zero. On the operator norm event the number of such entries is at most a constant times $n$ divided by the threshold squared. This contradicts the last display, proving the $W_2$ claim.

\subsection{Centering and normalization}

For any two centers take $q$ oriented from the minus center to the plus center, with any allowed choice if they coincide. Let $S_i$ be any assignment with empirical mean $m$, reversing orientation and signs for the following calculation if $m<0$. Put $a=\sqrt{1-m^2}$ and write $h=n^{-1}\sum_i (S_i-m)X_i^\top q/a$ and $p_s=(1+sm)/2$. Completing the square, for two nonempty assigned groups the gain evaluated with these assignments and centers $c_s$ is exactly
\[
  \|\bar X\|^2+h^2-
     \sum_{s=\pm1} p_s\left\|c_s-\bar X-\frac{s-m}{a}h q\right\|^2 .
\]
Indeed the centers have the same component perpendicular to $q$. A one-cluster assignment gives at most $\|\bar X\|^2$. In all cases $\|\bar X\|^2\to u^2$ in probability. The score bound applies also to $-h$ by using $-q$. For $|m|$ bounded away from one, pass to subsequential joint weak limits of projections and signs. The signed first moment converges, giving $|h|\le A-\eta_u m^2+o_p(1)$ by~\eqref{eq:imbalance}. If the smaller group has proportion $p\to0$, direct centering and Cauchy--Schwarz give
\[
 |h|\le\frac{\|\mat_I\|_{\op}/\sqrt n+\sqrt p\|\bar X\|}{\sqrt{1-p}}
                   \le u+o_p(1)
\]
by~\eqref{eq:sparse}, with $I$ the smaller group. The same holds for random $p=o_p(1)$ by choosing a deterministic vanishing upper bound with high probability. Equivalently one can argue by subsequences of violating samples, imposing~\eqref{eq:sparse} with successively smaller fixed proportions and errors tending to zero by the same net proof.

Thus $u^2+A^2$ is an upper bound. Approaching it forces $m=o_p(1)$, $|h|=A+o_p(1)$ and a vanishing sum of squared errors. Orientation forces $h>0$ with high probability by subtracting the center approximations. Since $|h|\le (L(q)+|m|\|\bar X\|)/a$, we have $L(q)\to A$. The law just proved gives $\bar X^\top q=o_p(1)$, and the center approximations yield the assertion. For fresh data $Z$, condition on the fitted centers and all training information. Replacing the centers by $\bar X\pm A q$ costs $o_p(1)$ in conditional expectation by the bounded norms and Gaussian first moments in the directions of the perturbations. The new loss is
\[
           d+\|\bar X\|^2+A^2-2A\,\E[|q^\top(Z-\bar X)|\mid\mat,q] .
\]
Subtracting the population loss $d-2/\pi$ gives the excess in Theorem~\ref{th:law}. The population formula also follows by taking $Y$ standard Gaussian and using~\eqref{eq:signprice} with $\lambda=0$ to maximize its normalized score at $m=0$.

For fixed $m$ rounds, now using $z$ for the imbalance, the identity gives $G_m\le u^2+H_m^2$ by the uniform Lipschitz bound in Section~\ref{sec:prices}. Conversely choose a law and a sign with fixed $|z|<1$ approaching $H_m$. Sort projections and assign the top $(1+z)/2$ fraction the plus sign, rounding to the nearest count and orienting for positive score. For fixed proportion this maximizes the signed first moment by rearrangement. Rounding costs $o_p(1)$ by Cauchy--Schwarz and bounded empirical second moments. The choices $c_s=\bar X+(s-z)h q/a$ with the actual empirical parameters give zero penalty. Reassignment can only improve the result. Sorting can be replaced by linear-time selection. This proves $G_m=u^2+H_m^2$. Reading the projections and computing the mean take one additional round if charged.

\subsection{Sharpness for exact fits}

Thus every near optimum has only a vanishing fraction of projections inside any strictly smaller interval, and a positive fraction as soon as the interval extends beyond the threshold. For an exact binary maximizer with $q=\mat^\top s/\|\mat^\top s\|$ there is a simple check. Flipping sign $i$ requires
\[
                  s_i X_i^\top q\ge\|X_i\|^2/\|\mat^\top s\|.
\]
The right side converges to $u^2/A$ uniformly by Gaussian concentration. The deterministic inequality is familiar in $L_1$ principal component analysis \citep[Proposition~3]{bitflip}. The support calculation proves sharpness. The gap here is in the projections. In spin notation, removing the diagonal from $\mat\mat^\top/n$ gives a signed local field with limiting law $A|X_1|$, whose support begins at zero.

For a globally optimal two-means partition, use the empirical $m,a,h,q$ from this section. Each center equals its assigned group mean, since any strict decrease of assigned error would improve the fit. Then $\mat^\top(s-m\mathbf 1)/n=ahq$. Moving point $i$ and refitting both centers cannot increase $h^2$. Expanding the two squared norms with new imbalance $m-2s_i/n$ gives, whenever neither group becomes empty,
\[
    s_i\big(q^\top(X_i-\bar X)+mh/a\big)
                  \ge \frac{\|X_i-\bar X\|^2+h^2}{n a h}.
\]
The right side again tends uniformly to $u^2/A$. Balance and the limiting support show that the smallest signed distance to the fitted bisector tends to this value in probability. These claims use attainment of the limiting bounds, proved next.
\section{The exact cost of delayed prediction}\label{sec:hopround}

Return to $m$ product rounds. We prove both $m(A-A_m)\to C_u$ and $m(A-H_m)\to C_u$. The constant in Theorem~\ref{th:hopround} is finite and positive since $c>0$, $\gamma$ is integrable and $\dd\gamma$ has full support. In particular $k'=\gamma/R^2$ almost everywhere.

\lead{Two separate costs of a time interval.}
Write $k=1/R$. In the discrete representation of $\mathcal L_{1,m}(u)$ use $J=m+1$ steps with times $0=t_0\le\cdots\le t_J=1$ and lengths $\Delta_j=t_j-t_{j-1}$. A zero length is allowed and has no new information. The extra date corresponds to reading out the direction after the last transpose reply. Couple the Gaussian increments to $B$, without revealing any extra bridges at time zero. For a feasible displacement $U=uD$ let $p_j$ be the squared $L^2$ norms of its conditional mean increments at the discrete times $t_j$, starting with its initial projection at $j=0$. Then $p_J=0$ and
\[
        \sum_{l=0}^{J-1}p_l\le u^2(1-t_1),\qquad
        \sum_{l=j}^{J-1}p_l\le u^2(1-t_j)\quad (1\le j<J).
\]
Thus summation by parts, even relaxing the total bound to $u^2$, gives
\[
     \sum_{j=0}^{J-1} k(t_j)p_j\le
                     u^2\sum_{j=1}^J k(t_{j-1})\Delta_j .
\]
For a binary sign $S$ on this discrete experiment, let $z=\E S$, $a=\sqrt{1-z^2}>0$. Include ties in the seed. Use $\Gamma_S$ for its conditional squared mean in the continuous Brownian filtration. The discrete conditional means agree at all grid points since the unused bridges are independent of the sign and discrete input.

Apply the quadratic upper bound on $\E[U(S-z)]/a$ at the displayed prices, optimizing each martingale increment separately. The conjugate cost for the sign increment on $(t_{j-1},t_j]$ is half its standardized variance times $R(t_j)$, taken as zero for the last increment since $p_J=0$. We may bound that last price reciprocal by $R(1)$. Keeping the initial contribution at $R(0)$, compare to the continuous price at the same imbalance. The more precise bound is
\begin{align}
 2\left(A-\frac{\E[(B_1+U)(S-z)]}{a}\right)
 &\ge u^2\sum_{j=1}^J\int_{t_{j-1}}^{t_j}(k(t)-k(t_{j-1}))\dd t \notag\\
 &\quad+\frac1{a^2}\sum_{j=1}^J\int_{(t_{j-1},t_j]}
                         (R(t)-R(t_j))\dd\Gamma_S(t).
 \label{eq:bothroundloss}
\end{align}
Indeed the continuous objective at $R$ and imbalance $|z|$ is at most $A$ by~\eqref{eq:balancediff} and approximation of $R$ by piecewise linear interpolants. In the case of the absolute value use the same bound with the left side $2(A-\E S(B_1+U))$ and coefficient one on the second sum, with no centering at any step. For the standardized score choose the sign of the numerator positive. The continuous bound also leaves $2\eta_u z^2$ on the right by~\eqref{eq:imbalance}.

\lead{Converse for every schedule.}
Consider either score within $O(1/m)$ of $A$ and pass to a sequence of actual discrete representations, since both scores are Lipschitz in $W_2$ uniformly in the imbalance. For the centered score $z=o(1)$ by \eqref{eq:imbalance}, retaining the additional loss $\eta_u z^2$ in the comparison. Thus for both scores $\E S(B_1+U)\to A$. The uniqueness argument after~\eqref{eq:predictor} used no optimality of $S$ given $Y$ apart from the final score. In the continuous embedding, $\int k\,\dd\Gamma_U\le\sum_{j=0}^{J-1}k(t_j)p_j$ by right endpoint pricing, so the budget needed there holds. The argument yields $\|S-b_1\|_2=o(1)$, coupling to the optimal diffusion driven by the same Brownian motion. Consequently
\[
                \|\dd\Gamma_S-M(t)\dd t\|_{\rm TV}=o(1).
\]
Indeed on every partition, including the initial atom, the sum of the absolute differences of squared increment norms is bounded by $2\|S-b_1\|_2$ by orthogonality and Cauchy--Schwarz. This gives the asserted measure bound by interval approximation.

The first sum in~\eqref{eq:bothroundloss} forces the mesh to vanish since $k$ is strictly increasing. On intervals contained in $[\delta,1-\delta]$, for any fixed $0<\delta<1/2$, it forces $\sum\Delta_j^2=O_\delta(1/m)$ since $k'=\gamma/R^2$ is bounded below there by a positive constant. Keep the intervals in that compact set with $0<\Delta_j\le L/m$. This loses length $O_\delta(1/L)+o(1)$ within the compact set. On the retained intervals, replacing $\dd\Gamma_S$ by $M\dd t$ costs $o(1/m)$ for fixed $\delta,L$ by the variation bound and the local Lipschitz bound on $R$. We can take the coefficient of the second sum to be one, weakening the inequality when necessary. Each of the two sums, including the respective factors $u^2$ and one, now equals
\[
               \frac{u^2}2\sum_{\rm kept} k'(t_{j-1})\Delta_j^2+o(1/m).
\]
Here use right derivatives, $\gamma M=u^2 k'$, uniform continuity of $M$ and bounded variation of $\gamma,k'$ on the compact set. For example the error from replacing $\gamma$ on each interval by its left endpoint value is at most a constant times $(L/m)^2$ times its total variation. By Cauchy--Schwarz,
\[
 (m+1)\sum_{\rm kept} k'(t_{j-1})\Delta_j^2
          \ge\left(\sum_{\rm kept}\sqrt{k'(t_{j-1})}\,\Delta_j\right)^2 .
\]
Send $m$ to infinity, $L$ to infinity and $\delta$ to zero, in that order. This gives the claimed lower bound on loss.

\lead{A schedule attaining the constant.}
Take $t_j=s(j/J)$ with $s$ smooth increasing from zero to one and $s'$ positive in the interior, vanishing quadratically at both ends. Write
\[
       d_j=\int_{t_{j-1}}^{t_j} R\,\dd b,\qquad
       U=\sum_{j=1}^{J-1}\sqrt{\Delta_{j+1}/\Delta_j}\ d_j .
\]
The $d_j$ are orthogonal of squared norms $u^2\Delta_j$. Simulate the Brownian paths within steps by independent bridges supplied at time zero, so $d_j$ is available just after step $j$. Even the partial sums as predictors give all the required bounds in~\eqref{eq:remaining}, including the strengthened total. Before step $j$ the sum through $j-1$ leaves squared error $u^2\sum_{l=j}^{J-1}\Delta_{l+1}=u^2(1-t_j)$. Orthogonality here is unconditional in the original Brownian experiment. Advance knowledge of bridges can only improve the best prediction. The converse uses fresh independent bridges. Use $S=b_1$, which is fair. With $\bar k_j$ the average of $k$ on the interval and $\Delta_{J+1}=0$, the loss of its signed score is
\[
 A-\E S(B_1+U)
       =u^2\sum_{j=1}^J\bar k_j(\Delta_j-\sqrt{\Delta_j\Delta_{j+1}}).
\]
This follows from $\E S d_j=\int_{t_{j-1}}^{t_j} R M=u^2\Delta_j\bar k_j$. Either optimized score is at least this signed score.

Split each parenthesis into half the difference of lengths plus half the squared difference of square roots. Since $\sqrt{s'}$ is Lipschitz, taking norms on consecutive intervals gives $|\sqrt{\Delta_j}-\sqrt{\Delta_{j+1}}|=O(J^{-3/2})$ including the last. Thus only the first part contributes on the scale $m$. By uniform second differences and integration by parts,
\[
 m\sum_j\bar k_j(\Delta_j-\Delta_{j+1})
  \ \longrightarrow\ -\int_0^1 k(s(y))s''(y)\dd y
            =\int_0^1 k'(s(y))s'(y)^2\dd y .
\]
The last interval has $\Delta_J=O(J^{-3})$. The infimum of this energy is $(\int\sqrt{k'})^2$. Indeed in terms of the density $f=(s^{-1})'$ the energy is $\int k'/f$, minimized by the density proportional to $\sqrt{k'}$. Clip this density from below and above and renormalize. The energy converges by integrability of $k'$ and $\sqrt{k'}$. Smooth approximation at fixed bounds then suffices by dominated convergence. Finally for the resulting smooth inverse maps $s$, precompose by a smooth change of time with uniformly bounded derivative tending to one in the interior and vanishing quadratically at both ends. Such maps are obtained by tapering the constant derivative in shrinking endpoint intervals and renormalizing. Substitution back to the original time and dominated convergence prove energy convergence.

The grids give $O(1/m)$ loss, justifying the restriction to such sequences in the converse. Take the fixed-$m$ approximation error arbitrarily small before increasing $m$. The two limits follow, and $A^2-H_m^2=(A-H_m)(A+H_m)$ gives the training constant. For centers returned inside the budget, the achievable bound with $m-1$ direction rounds and the upper bound with $m$ rounds have this same equivalent.

\lead{Stable attainment on a given instance.}
In fact take a grid from the construction and use the stable realization of Section~\ref{sec:prices}. Given $q$, return $\bar X\pm A q$. Their gain is
\[
 \|\bar X\|^2-A^2+\frac{2A}n\sum_i |X_i^\top q-\bar X^\top q| .
\]
The centered absolute moment of the target dominates its fair signed score since $\E S=0$, and varies by at most twice the $W_2$ error. Thus the same algorithm approaches both unrestricted optima, with stable orientation and the stated cost for fixed accuracy. For the binary identity commute the two maxima in $n^{-1}s^\top\mat q$. Returning the signs of $\mat q$ gives signed-sum norm divided by $n$ at least $L(q)$. This proves Theorems~\ref{th:fit}--\ref{th:hopround}.\fin
\section{Verification and disclosure}

The companion \href{https://github.com/joshnunley/gaussian-two-means-rounds/tree/v2.0.0}{\texttt{gaussian-two-means-rounds}} contains a complete Lean~4 proof of Theorems~\ref{th:fit}, \ref{th:law} and~\ref{th:hopround}. No result of another paper is assumed, and Lean reports only the three standard axioms. For Theorem~\ref{th:hopround} Lean proves $m(A-A_m)\to C_u\in(0,\infty)$ and $m(u^2+A^2-G_m)\to2AC_u$, with the same limit when the centers are returned within the budget. That $A_m$ and $G_m$ are the optima of actual procedures with $m$ rounds is part of what is proved. For Theorem~\ref{th:fit} it proves convergence in probability of the three maxima, and their attainment by one deterministic procedure with a stable direction, a fixed number of products of one column and $O(nd)$ real operations. The count includes the signs and the two centers. An operation is arithmetic, a square root, a choice by a comparison, or one of the predictors, which are finitely many fixed functions of a bounded number of variables. Lean also proves that the projections on all near optima converge in $W_2$ to one symmetric law with density at most $1/\sqrt{2\pi}$ and support exactly $(-\infty,-u^2/A]\cup[u^2/A,\infty)$, and the claims of Theorem~\ref{th:law} on balance, positions of the centers, test loss and exact fits. The description~\eqref{eq:predictor} is proved too. For every Brownian motion, the end of the diffusion of Section~\ref{sec:variation}, shifted away from zero by $c$, has this law.

Except for~\eqref{eq:predictor}, the formal proof works on finite time grids. Backward recursions replace the diffusion of Sections~\ref{sec:variation} to~\ref{sec:sample}, and near-optimal signs are compared directly. In place of Section~\ref{sec:hopcross}, Lean proves~\eqref{eq:movingcross} with $\ge$ instead of $>$ for finitely many constant slopes and a smoothed terminal absolute value. The shape that this gives for $\Gamma-\int u^2/R^2$ on an interval of constant slope passes to the limit, and it is enough for contact at every time. This argument does not use the estimates cited in that section. The results used from~\cite{restricted} are proved in its own companion and rebuilt with this one. So is the upper bound in Theorem~1 of~\cite{full}, which gives the bounds that hold for all directions, splits and centers at once.

For Theorem~\ref{th:law} the formal proof takes a partly different route. A comparison of a small group of rows with extra rows replaces Lemma~\ref{lem:deletion}. The value $R(1)=u^2/A$ comes from changing the speed at which a nearly optimal sign is played. The limiting law is characterized as the common limit along near optima. For~\eqref{eq:predictor}, $v$ is defined as the limit of the recursions, and Lean proves its equation integrated in time. The noise is additive, so the diffusion is solved path by path. Paths with small time steps converge to it, and the laws of their ends converge to the limiting law before the shift. Here $U_*$ has the second form in~\eqref{eq:predictor}, without a stochastic integral. For an exact two-means fit, one point changes its group and both centers move by twice its distance divided by $n$, in place of refitting them.

No simulation or numerical optimization is used to certify a value or inequality.

OpenAI models contributed to the mathematical development, drafting, literature checks and proof review. OpenAI Codex (GPT-6) developed the first version of the companion. Claude (Anthropic) formalized Theorems~\ref{th:fit}, \ref{th:law} and~\ref{th:hopround} in Lean, working from the written proofs by OpenAI Codex (GPT-6). Model review is separate from human checking.
\begingroup\small\raggedright

\endgroup
\end{document}